\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in,bottom=0.85in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Clique numbers of zero-divisor graphs of 3 x 3 and 4 x 4 matrices over finite fields},
  pdfauthor={Responsible person: Yufeng Liu}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb{F}}

\title{Clique numbers of zero-divisor graphs of\\ $3\times3$ and $4\times4$ matrices over finite fields}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{Version 5, 31 December 2026}

\begin{document}
\maketitle

\begin{abstract}
\DJ uri\'c, Jev\dj eni\'c and Stopar introduced a compressed zero-divisor graph $\overline\Theta(R)$ of a finite ring and asked for the clique number of $\overline\Theta(M_n(\F_q))$. We prove that it equals $2q+5$ for $n=3$, and $2q+2$ if every vertex of a clique is also required to carry a loop. The same argument shows that the zero-divisor graph of $M_3(\F_q)$ itself has clique number $2q^2-q+2$. For $n=4$ we prove that it equals $3q^2+2q+7$, and that the zero-divisor graph of $M_4(\F_q)$ has clique number $q^4+2q^3-2q^2+3$. The upper bounds rest on one weighted inequality for point--line pairs in the projective plane; for $n=4$ it is applied inside planes and point quotients of $\mathrm{PG}(3,q)$. All theorems are formally verified in Lean~4.
\end{abstract}

\section{Introduction}
Let $R$ be a finite ring with identity. Call $a,b\in R$ \emph{associated} if $a=bu=vb$ for units $u,v$. The graph $\overline\Theta(R)$ of~\cite{djs} has as vertices the classes of all elements of $R$, with an edge between $[x]$ and $[y]$ if $xy=0$ or $yx=0$; loops are allowed. For $R=M_n(\F_q)$ the authors determined the largest \emph{directed} cliques and asked for the size of the largest clique in $\overline\Theta(M_n(\F_q))$ \cite[Question~3.8]{djs}. By a clique we mean a set of vertices any two distinct members of which are adjacent. Since directed cliques are defined in~\cite{djs} with loops included, we also treat the stricter reading. A public repository~\cite{l4h} records a Lean proof of an expression for this clique number for every $n$, as an alternating sum over all sets of non-adjacent pairs; the expression is valid for any finite graph and does not give the value.

The zero-divisor graph $\Gamma(R)$ has as vertices the nonzero $x$ with $xy=0$ or $yx=0$ for some $y\ne0$, and distinct vertices are adjacent if $xy=0$ or $yx=0$. Zero-divisor graphs of matrix rings were studied by Akbari and Mohammadian in their directed form~\cite{am1,am2}. Let $\omega$ denote the clique number.

\begin{theorem}\label{A} $\omega(\Gamma(M_3(\F_q)))=2q^2-q+2$ for every prime power $q$. \end{theorem}
\begin{theorem}\label{B} $\omega(\overline\Theta(M_3(\F_q)))=2q+5$ for every prime power $q$. \end{theorem}
\begin{theorem}\label{C} The largest set of vertices of $\overline\Theta(M_3(\F_q))$ in which any two members, equal or not, are adjacent has $2q+2$ elements. \end{theorem}
\begin{theorem}\label{D} $\omega(\overline\Theta(M_4(\F_q)))=3q^2+2q+7$ for every prime power $q$. \end{theorem}
\begin{theorem}\label{E} $\omega(\Gamma(M_4(\F_q)))=q^4+2q^3-2q^2+3$ for every prime power $q$. \end{theorem}

Theorems~\ref{A}--\ref{C} are proved in Sections 2--4 and Theorems~\ref{D} and~\ref{E} in Sections 5--8. The cases $n\ge5$ are not treated.

\section{Reduction to the projective plane}
A nonzero singular $x\in M_3(\F_q)$ has rank $1$ or $2$. A rank-one matrix $x=uh^{\mathsf T}$ determines a point $P=[u]$ and a line $\ell=\{[w]:h^{\mathsf T}w=0\}$ of the projective plane over $\F_q$, and the matrices with a given pair $(P,\ell)$ are the $q-1$ nonzero multiples of one of them; they form one associatedness class. Call $(P,\ell)$ a \emph{flag} if $P\in\ell$ and an \emph{antiflag} otherwise. For $y=u'h'^{\mathsf T}$ we have $xy=(h^{\mathsf T}u')\,uh'^{\mathsf T}$, so $xy=0$ if and only if $P'\in\ell$. In particular $x^2=0$ exactly for flags.

Let $C$ be a set of nonzero singular matrices with $xy=0$ or $yx=0$ for all distinct $x,y\in C$.
\begin{itemize}
\item At most one member of $C$ has rank $2$, since $xy=0$ forces $\operatorname{rk}x+\operatorname{rk}y\le3$.
\item Let $F$ and $N$ be the sets of flags and antiflags of the rank-one members. Any two distinct members $(P,\ell),(P',\ell')$ of $F\cup N$ satisfy $P\in\ell'$ or $P'\in\ell$. Two matrices of the same antiflag are not adjacent, so $C$ contains at most $(q-1)|F|+|N|$ matrices of rank one.
\item Let $Z$ be the set of rank-two members and $z\in Z$, let $m$ be the line given by the image of $z$ and $K$ the point given by its kernel. For $x=uh^{\mathsf T}$, $zx=0$ means $P=K$ and $xz=0$ means $\ell=m$. So every $(P,\ell)\in F\cup N$ satisfies $\ell=m$ or $P=K$.
\end{itemize}

\section{The inequality}
\begin{lemma}\label{key}
Let $F,N,Z$ be as above and $w\ge1$ an integer. Then $|F|\le 2q+1$ and $w|F|+|N|+|Z|\le(2q+1)w+3$.
\end{lemma}

We use the following fact. A digraph on $n$ vertices with at least one arc between any two distinct vertices has at least $\binom n2$ arcs; hence if all out-degrees, or all in-degrees, are at most $d$, then $n\le 2d+1$. Note also that two distinct members of $N$ have distinct points and distinct lines: if $(P,\ell),(P,\ell')$ are antiflags then neither $P\in\ell'$ nor $P\in\ell$, and dually.

\begin{proof}[Proof, case I: two distinct flags share a point or a line]
Transposition of matrices exchanges points and lines and preserves the hypotheses, so let $(P_0,\ell_1),(P_0,\ell_2)\in F$ with $\ell_1\ne\ell_2$. If $(P,\ell)\in F\cup N$ and $P_0\notin\ell$, then $P$ lies on $\ell_1$ and on $\ell_2$, so $P=P_0$. Thus $P=P_0$ or $P_0\in\ell$. Let $(R,m),(R',m')$ be flags with $R,R'\ne P_0$; both lines pass through $P_0$. If $R\in m'$ then $m'=P_0R=m$, and similarly if $R'\in m$. So all flags with point other than $P_0$ lie on one line $\ell_0$ through $P_0$. There are at most $q+1$ flags at $P_0$ and at most $q$ others, so $|F|\le 2q+1$.

The antiflags are of two kinds: at most one has point $P_0$, and the set $G$ of the others consists of antiflags with line through $P_0$. For $(a,b),(a',b')\in G$ we have $a\in b'$ if and only if $b'=P_0a$, so each point of $G$ lies on at most one line of $G$, and $|G|\le3$. If $z\in Z$, the two flags at $P_0$ force $K=P_0$; then every member of $G$ has line $m$, so $|G|\le1$.

If there is no flag with point other than $P_0$, then $|F|\le q+1$ and $|N|+|Z|\le4$, and $w(q+1)+4\le(2q+1)w+3$. Otherwise let $(R,\ell_0)\in F$ with $R\ne P_0$. Each $(a,b)\in G$ has $a\in\ell_0$ or $R\in b$, and $R\in b$ means $b=\ell_0$. At most one member of $G$ has $b=\ell_0$. If $(a,b),(a',b')$ are two members with $b,b'\ne\ell_0$, then $a,a'\in\ell_0$, and $a\in b'$ would give $b'=P_0a=\ell_0$; hence there is at most one such member. So $|G|\le2$ and $|N|\le3$. If $z\in Z$, then $K=P_0$ and the flag $(R,\ell_0)$ gives $m=\ell_0$, so $|G|\le1$ and $|N|\le2$. In both cases $|N|+|Z|\le3$.
\end{proof}

\begin{proof}[Proof, case II: the flags have distinct points and distinct lines]
Draw an arc $x\to y$ if the point of $y$ lies on the line of $x$. Between two flags there is exactly one arc, because $P'\in\ell$ and $P\in\ell'$ imply $\ell=\ell'$. A line has $q+1$ points, one of which is the point of its own flag, so out-degrees among flags are at most $q$ and $n=|F|\le 2q+1$. Suppose $n\ge 2q$. Then the number $\binom n2$ of arcs exceeds $n(q-1)+1$, so at least two flags have out-degree $q$: all $q+1$ points of their lines are points of flags. Two lines have only one common point, so $n\ge 2q+1$. Hence $n=2q+1$, every out-degree is $q$, and three lines with all their points among these $n$ points cover at least $3(q+1)-3=3q>2q+1$ points, which is impossible. Therefore
\[ |F|\le 2q-1 .\]
Recall $|Z|\le1$.

\emph{$F=\emptyset$.} Among antiflags out-degrees are at most $q+1$, so $|N|\le 2q+3$ and $|N|+|Z|\le 2q+4\le(2q+1)w+3$.

\emph{$F=\{(P,\ell)\}$.} Each $(a,b)\in N$ has $a\in\ell$ or $P\in b$. Let $N_1=\{(a,b)\in N: P\in b\}$ and $N_2=N\setminus N_1$. In $N_1$ we have $a\ne P$, and $a\in b'$ forces $b'=Pa$; so in-degrees are at most $1$ and $|N_1|\le3$. In $N_2$ all points lie on $\ell$, and a line $b\ne\ell$ meets $\ell$ in one point; so $|N_2|\le3$. Hence $w|F|+|N|+|Z|\le w+7\le(2q+1)w+3$.

\emph{$|F|\ge2$.} Choose flags $(P_1,\ell_1),(P_2,\ell_2)$ with $P_1\in\ell_2$; then $P_2\notin\ell_1$. Every $(a,b)\in N$ satisfies ($a\in\ell_1$ or $P_1\in b$) and ($a\in\ell_2$ or $P_2\in b$). Split $N$ according to which of $P_1,P_2$ lie on $b$.
\begin{itemize}
\item[(A)] Both: $b=P_1P_2=\ell_2$, so there is at most one.
\item[(B)] Only $P_1$: then $a\in\ell_2$ and $a\ne P_1$. For two members, $a\in b'$ would give $b'=P_1a=\ell_2\ni P_2$. So there are no arcs, and there is at most one.
\item[(C)] Only $P_2$: then $a\in\ell_1$ and $a\ne P_2$, and $a\in b'$ forces $b'=P_2a$; so there are at most three.
\item[(D)] Neither: $a\in\ell_1\cap\ell_2=\{P_1\}$, so there is at most one.
\end{itemize}
If $(P_1,d)$ is of type (D) and $(a,b)$ of type (C), then $a\in d$, since $P_1\notin b$; as $d\ne\ell_1$, $a$ is the point $d\cap\ell_1$, so there is at most one member of type (C). In all cases $|N|\le5$.

A member $z\in Z$ satisfies $\ell=m$ or $P=K$ for every flag $(P,\ell)$. Each of the two conditions holds for at most one flag, so $Z=\emptyset$ if $|F|\ge3$. For $|F|=2$ we get $2w+|N|+|Z|\le 2w+6\le(2q+1)w+3$. For $|F|\ge3$ we get $w|F|+|N|\le(2q-1)w+5\le(2q+1)w+3$.
\end{proof}

\section{Proofs of the theorems}
Let $e_1,e_2,e_3$ be the standard basis, $E_{ij}$ the matrix units, and
\[ S_1=\{e_1h^{\mathsf T}: h\ne0,\ h_1=0\},\quad S_2=\{ue_3^{\mathsf T}: u_3=0,\ u_2\ne0\},\quad S_3=\{E_{11},E_{22},E_{33}\}. \]
These sets are disjoint, $|S_1|=q^2-1$, $|S_2|=q(q-1)$, and any two distinct members of $S_1\cup S_2\cup S_3$ have a vanishing product in one of the two orders. The members of $S_1\cup S_2$ have square zero, and they represent $2q+1$ distinct flags: the $q+1$ flags at $[e_1]$ and $q$ further flags on the line $e_3^{\mathsf T}w=0$.

\begin{proof}[Proof of Theorem~\ref{A}]
The set $S_1\cup S_2\cup S_3$ is a clique of order $2q^2-q+2$. Conversely the vertices of $\Gamma(M_3(\F_q))$ are the nonzero singular matrices, and by Section~2 and Lemma~\ref{key} with $w=q-1$ a clique has at most $(q-1)|F|+|N|+|Z|\le(2q+1)(q-1)+3=2q^2-q+2$ elements.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B}]
The class of $0$ together with the classes of the members of $S_1\cup S_2$ ($2q+1$ of them) and of $S_3$ is a clique of order $2q+5$. Conversely, the units form one class, adjacent only to the class of $0$, so a clique containing one has at most two elements. Otherwise remove the class of $0$ and choose representatives. Rank-one representatives have distinct pairs $(P,\ell)$, so by Lemma~\ref{key} with $w=1$ the clique has at most $1+|F|+|N|+|Z|\le 2q+5$ elements.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C}]
The class of $0$ and the classes of $S_1\cup S_2$ give $2q+2$ such vertices. Conversely a unit class carries no loop, and a rank-two matrix has nonzero square. So apart from $0$ all members are flag classes, at most $2q+1$ by Lemma~\ref{key}.
\end{proof}

\begin{remark}
The bound $|F|\le 2q+1$ for flags alone is the plane case of the determination of the largest cocliques in the Kneser graph on point--hyperplane flags~\cite{bbg}.
\end{remark}

\section{The case \texorpdfstring{$n=4$}{n=4}: subspace pairs}
Let $V=\F_q^4$, and call subspaces of dimension $1,2,3$ points, lines and planes. To a matrix $x\in M_4(\F_q)$ of rank $1,2$ or $3$ attach the pair $(A,B)=(\operatorname{Im}x,\ker x)$, with $\dim A+\dim B=4$. Two matrices are associated if and only if they have the same image and the same kernel, and $xy=0$ if and only if $\operatorname{Im}y\subseteq\ker x$. So two such pairs are adjacent if $A\subseteq B'$ or $A'\subseteq B$. A \emph{clique} below is a set of pairs that are pairwise adjacent.

\begin{theorem}\label{M} A clique of subspace pairs has at most $3q^2+2q+6$ elements. \end{theorem}

It suffices to treat a clique $M$ of maximum size. Then $M$ is maximal: a pair adjacent to all other members of $M$ belongs to $M$. A pair of rank one is a point and a plane $(a,H)$; call it a \emph{flag} if $a\subset H$ and an \emph{antiflag} otherwise. Let $T_1$ and $T_2$ be the sets of members with $\dim A=1$ and $\dim A=2$.

We use the following facts. A plane contains $q^2+q+1$ points and a point lies on $q^2+q+1$ planes; a line contains $q+1$ points and lies on $q+1$ planes.

\emph{(P) Plane lemma.} Lemma~\ref{key} with $Z=\emptyset$ applies to flags and antiflags of any projective plane of order $q$. We use it for the point--line pairs inside a plane $H$, and for the (line, plane) pairs through a point $p$ (the quotient plane at $p$): if $X$ is a set of flags and $Y$ a set of antiflags, pairwise adjacent, then $|X|\le 2q+1$ and $w|X|+|Y|\le(2q+1)w+3$.

\emph{(E) Arc lemma.} Let $T$ be a set, and $s,t$ maps with $s(x)\ne t(x)$, such that any two distinct $x,y\in T$ satisfy $s(x)=t(y)$ or $s(y)=t(x)$. Then $|T|\le3$ and $s$ and $t$ are injective on $T$; if $|T|=3$, the three elements form a directed triangle. Indeed $s(x)=s(y)$ with $x\ne y$ would give $s(y)=t(y)$, and dually; so every out-degree is at most one.

\section{Proof of Theorem~\ref{M}}
\subsection*{A member with $\dim A=3$}
Let $z=(H,p)\in M$. Another member $(A,B)$ satisfies $H\subseteq B$, so $B=H$ and $\dim A=1$, or $A\subseteq p$, so $A=p$ and $\dim B=3$. Among the members with $B=H$ there are at most $q^2+q+1$ flags and at most one antiflag, as two antiflags with the same plane are not adjacent. The same holds for the members with $A=p$. Hence $|M|\le 2q^2+2q+5$.

From now on $\dim A\le2$ for all members.

\subsection*{A member $(L_0,L_0)$ with $L_0$ a line}
Another $(A,B)\in T_2$ has $A=L_0$ or $B=L_0$, and there is at most one member of each kind: say $Z_L$ and $Z_R$ are these two sets, so $|T_2|\le1+|Z_L|+|Z_R|$. Every $(a,H)\in T_1$ has $a\subset L_0$ or $L_0\subset H$. At most $(q+1)^2$ members satisfy both. Let $U$ consist of those with $a\subset L_0$, $L_0\not\subset H$. We show $|U|+|Z_L|\le q^2+2$. Here $\pi=H\cap L_0$ is a point; let $U_0$ be the flags in $U$ (those with $a=\pi$) and $U_1$ the antiflags. Adjacency in $U$ means $a=\pi'$ or $a'=\pi$, so all members of $U_0$ have the same point $a_0$, and by (E) $|U_1|\le3$. If $(L_0,B)\in Z_L$, every member of $U$ has $a=B\cap L_0$, hence $|U_1|\le1$. If $U_0=\emptyset$ the claim follows from $|U_1|+|Z_L|\le4$. Otherwise $|U_0|$ is at most the number $q^2$ of planes through $a_0$ not containing $L_0$, and every member of $U_1$ has $a=a_0$ or $\pi=a_0$, so $|U_1|\le2$, and $|U_1|\le1$ if $Z_L\ne\emptyset$. This proves the claim. The dual claim bounds the members with $a\not\subset L_0$, $L_0\subset H$ together with $Z_R$. Altogether $|M|\le (q+1)^2+1+2(q^2+2)=3q^2+2q+6$.

\subsection*{No such member}
Now every $(A,B)\in T_2$ has $A\ne B$, and adjacency in $T_2$ means $A=B'$ or $A'=B$. By (E), $|T_2|\le3$. Maximality gives two closure rules. (i) If flags $(p,H),(p',H)\in M$ and $r\subset p+p'$ is a point, then $(r,H)\in M$. (ii) If flags $(p,H),(p,H')\in M$ and a plane $K$ contains $H\cap H'$, then $(p,K)\in M$. For (i), a member $(A,B)$ with $A\not\subseteq H$ must contain $p$ and $p'$ in $B$, hence $r$; (ii) is dual.

\subsubsection*{Case 1: some plane $H_0$ has $(p,H_0)\in M$ for all its points $p$}
Adjacency with these flags shows that $a\subset H_0$ for every $(a,H)\in T_1$ with $H\ne H_0$, and $L\subset H_0$ for every $(L,B)\in T_2$. The members of $T_1$ with plane $H_0$ are at most $q^2+q+1$ flags and at most one antiflag. For those with $H\ne H_0$ the map $(a,H)\mapsto(a,H\cap H_0)$ sends flags to flags of the plane $H_0$, with fibres of size at most $q$, and is injective on antiflags; images of adjacent pairs are adjacent. Let $F_0$, $N_0$ be the images. By (P), $|F_0|\le 2q+1$, $q|F_0|+|N_0|\le 2q^2+q+3$, and
\[ |M|\le q^2+q+2+q|F_0|+|N_0|+|T_2|.\]
If $|T_2|\le1$ this is at most $3q^2+2q+6$. If $|T_2|=2$, the two members are $(L,M'),(M',X)$. Each antiflag $(a,\ell)\in N_0$ has $\ell=L$, or else $a\subset M'\cap X$. There is at most one antiflag of each kind, so $|N_0|\le2$, and $q|F_0|+|N_0|\le 2q^2+q+2$ suffices. If $|T_2|=3$, the members are $(L_1,L_2),(L_2,L_3),(L_3,L_1)$ with lines in $H_0$, and every $(a,\ell)\in F_0\cup N_0$ satisfies ($\ell=L_1$ or $a\subset L_2$), ($\ell=L_2$ or $a\subset L_3$) and ($\ell=L_3$ or $a\subset L_1$). Hence an antiflag in $N_0$ has $a$ on all three lines, and a flag in $F_0$ either has $a$ on all three lines or has $\ell=L_i$ and $a$ equal to a prescribed intersection point. If the three lines pass through one point, then all members of $F_0\cup N_0$ have that point, so $|F_0|\le q+1$ and $|N_0|\le1$. If not, $N_0=\emptyset$ and $|F_0|\le3$. In both cases the bound holds.

\subsubsection*{Case 2: not Case 1, but some plane $H$ carries two flags $(p,H),(p',H)\in M$, $p\ne p'$}
Let $L_0=p+p'$. By (i) and because Case 1 is excluded, $(r,H)$ is a flag in $M$ exactly when $r\subset L_0$: if $r\not\subset L_0$ were one, rule (i) would fill all of $H$. So at most $q+1$ flags have plane $H$. Split the remaining members of $T_1$ into: $E$, flags $(a,B)$ with $B\ne H$, $a\not\subset H$; $R$, flags with $B\ne H$, $a\subset H$; $N_1$, antiflags with $a\subset H$; $N_2$, antiflags with $a\not\subset H$. Every member with $a\not\subset H$ has $L_0\subset B$, by adjacency with the flags $(r,H)$, $r\subset L_0$.

All members of $E$ have one plane $K_0$: two with different planes $B,B'$ would have $L_0=B\cap B'$, and adjacency would put $a$ or $a'$ into $L_0\subset H$. If $|E|\ge2$, the points of $E$ lie on one line $L_1\subset K_0$ not in $H$ (else $K_0$ would be as in Case 1), so $|E|\le q$. The map $(a,B)\mapsto(a,B\cap H)$ sends $R$ to flags of $H$ with fibres of size at most $q$ and is injective on $N_1$, so by (P), with $F_0,N_0$ the images, $|F_0|\le2q+1$, $q|F_0|+|N_0|\le 2q^2+q+3$, and $|R|+|N_1|\le 2q^2+q+3$. On $N_2$ apply (E) with $s=L_0+a$, $t=B$, two planes through $L_0$: so $|N_2|\le3$, and $s$ is injective with values different from $H$, so $|N_2|\le q$. Altogether
\[ |M|\le (q+1)+|E|+(2q^2+q+3)+|N_2|+|T_2|.\]
For $q\ge3$ this is at most $2q^2+3q+10\le 3q^2+2q+6$. For $q=2$ the right side is at most $22=3q^2+2q+6$ unless $|E|=2$ and $|T_2|=3$. In that case let $L_1$ be as above, $P=L_1\cap H$. Adjacency with the flags $(r,H)$ and with the two members of $E$ shows that $(L,M')\in T_2$ satisfies ($M'=L_0$ or $L\subset H$) and ($M'=L_1$ or $L\subset K_0$). The second components of the three members are distinct by (E), so one of them, $z=(L,M')$, has $M'\ne L_0,L_1$; then $L=H\cap K_0=L_0$. Write the triangle as $(L_0,M'),(M',X),(X,L_0)$. Then $X\ne L_0$, so $M'\subset H$; hence $M'\not\subset K_0$ (else $M'=L_0$), and so $X=L_1$. Adjacency with $(M',L_1)$ shows that each $(a,\ell)\in F_0\cup N_0$ has $\ell=M'$ or $a=P$. Hence $|N_0|\le2$, and $2|F_0|+|N_0|\le 12$. So $|M|\le 3+2+12+2+3=22$.

\subsubsection*{Case 3: every plane carries at most one flag of $M$}
First a bound at a point $p_0$. Let $X$ be a set of flags $(a,B)\in M$ with $a\ne p_0\subset B$ and $Y$ a set of antiflags with $p_0\subset B$. Then $(a,B)\mapsto(p_0+a,B)$ maps into the quotient plane at $p_0$, preserves flags, antiflags and adjacency, and is injective on $X$ (one flag per plane) and on $Y$ (two antiflags with the same image are not adjacent). By (P) with $w=1$, $|X|+|Y|\le 2q+4$.

\emph{3a: some point $p_0$ has flags on two planes $H_1,H_2$, and $(p_0,H)\in M$ for all planes $H\supset p_0$.} A member $(a,B)$ with $p_0\not\subset B$ has $a=p_0$, and so has every flag. Hence there are at most $q^2+q+1$ flags, at most $2q+4$ antiflags with $p_0\subset B$, and at most one with $p_0\not\subset B$. So $|M|\le q^2+3q+9$.

\emph{3b: two such planes, but not all planes through $p_0$.} Let $L=H_1\cap H_2$. By (ii) every plane through $L$ carries a flag at $p_0$, and no other plane does (a further one would, by (ii), force all planes through $p_0$). So at most $q+1$ flags have point $p_0$. Let $(a,B)$ be a member with $p_0\not\subset B$; adjacency shows $a\subset L$. Among such flags no point occurs twice: from two planes for $a$, rule (ii) gives $(a,K)\in M$ for the plane $K=(B\cap B')+p_0$, which contains $L$, so $K$ carries two flags. Hence there are at most $q$ of them. Such antiflags form a set to which (E) applies with $s=a$, $t=L\cap B$, so there are at most three. The other members of $T_1$ number at most $2q+4$. So $|T_1|\le 4q+8$ and $|M|\le 4q+11$.

\emph{3c: every point also carries at most one flag.} We may assume $T_1\ne\emptyset$. Take $x_0=(p_0,H_0)\in T_1$, a flag if there is one. The other members $(a,B)$ with $p_0\subset B$ number at most $2q+4$ by the bound at $p_0$. Those with $p_0\not\subset B$ have $a\subset H_0$ and $B\ne H_0$, and $(a,B)\mapsto(a,B\cap H_0)$ maps them injectively into the plane $H_0$, so they also number at most $2q+4$ by (P). So $|M|\le 4q+12$.

In 3a--3c the bound is at most $3q^2+2q+6$ for every $q\ge2$. \qed

\section{Proof of Theorem~\ref{D}}
\emph{Upper bound.} The unit class is adjacent only to the class of $0$, so a clique containing one has at most two elements. Otherwise the classes other than $[0]$ form a clique of subspace pairs, and Theorem~\ref{M} gives at most $3q^2+2q+7$.

\emph{Lower bound.} Let $e_1,\dots,e_4$ be the standard basis and
\begin{gather*}
S_A=\{e_4h^{\mathsf T}: h\ne0,\ h_4=0\},\qquad S_B=\{(e_3+se_4)h^{\mathsf T}: s\in\F_q,\ h\ne0,\ h_3=h_4=0\},\\
S_C=\{ue_1^{\mathsf T}: u_1=0,\ u_2\ne0\}.
\end{gather*}
Any two members of $S_A\cup S_B\cup S_C$ have a vanishing product in one of the two orders, all have square zero, and they represent $(q^2+q+1)+(q^2+q)+q^2=3q^2+2q+1$ classes. Add the four antiflags $e_1e_1^{\mathsf T}$, $e_4(1,1,1,1)$, $e_3e_3^{\mathsf T}$, $e_2e_2^{\mathsf T}$, the rank-two matrix $Z_0=e_3e_1^{\mathsf T}+e_4e_2^{\mathsf T}$ (with $Z_0^2=0$) and the zero matrix. These six are adjacent to each other and to $S_A\cup S_B\cup S_C$, giving $3q^2+2q+7$ classes. \qed

\section{Proof of Theorem~\ref{E}}
The vertices of $\Gamma(M_4(\F_q))$ are the nonzero singular matrices. Matrices with the same pair $(A,B)$ are adjacent to each other if $A\subseteq B$ and not adjacent otherwise. So a clique of $\Gamma(M_4(\F_q))$ has at most $\sum_{(A,B)\in T}w(A,B)$ elements, where $T$ is the set of pairs of its members, a clique of subspace pairs, and $w(A,B)$ is the number of injective linear maps $V/B\to A$ if $A\subseteq B$, and $1$ otherwise. Thus $w=q-1$ on flags, $w=g=(q^2-1)(q^2-q)$ on pairs $(L,L)$, and $w=1$ elsewhere (note that $A\not\subseteq B$ if $\dim A=3$).

\emph{Upper bound.} If $T$ contains no pair $(L,L)$, then $w\le q-1$ on $T$, and Theorem~\ref{M} gives $\sum w\le(q-1)(3q^2+2q+6)\le q^4+2q^3-2q^2+3$. Suppose $(L_0,L_0)\in T$ with $L_0$ a line. No member has $\dim A=3$, since it would not be adjacent to $(L_0,L_0)$. We are in the second case of the proof of Theorem~\ref{M}. The members of $T_1$ with $a\subset L_0\subset H$ are at most $(q+1)^2$ flags. With the notation there, $(q-1)|U_0|+|U_1|+|Z_L|\le(q-1)q^2+2$: if $U_0=\emptyset$ the left side is at most $4$, and otherwise $|U_0|\le q^2$ and $|U_1|+|Z_L|\le2$. The same holds on the dual side. Hence
\[\sum_T w\le g+(q-1)(q+1)^2+2\bigl((q-1)q^2+2\bigr)=q^4+2q^3-2q^2+3.\]

\emph{Lower bound.} Let $K$ be the set of the $q^4-1$ nonzero matrices with image in $\langle e_3,e_4\rangle$ and kernel containing $\langle e_3,e_4\rangle$; all their products vanish. Add the $(q-1)q^2$ matrices $e_4h^{\mathsf T}$ with $h_3\ne0$, $h_4=0$, the $(q-1)q^2$ matrices of $S_C$, and the four antiflags of Section~7. These additional flags lie in $S_A\cup S_C$, and a direct check shows that each of them and each antiflag has a vanishing product with every member of $K$ in one of the two orders. The total is $q^4-1+2(q-1)q^2+4=q^4+2q^3-2q^2+3$. \qed

\section{Formal verification}
\sloppy
All statements are verified in Lean~4 (v4.36.0) with Mathlib (v4.36.0); the only axioms used are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The files are \texttt{Proofs/ZdgInc.lean}, \texttt{Proofs/ZdgMat3.lean}, \texttt{Proofs/ZdgMat4.lean}, \texttt{Proofs/ZdgMat4Main.lean}, \texttt{Proofs/ZdgMat4Graph.lean}, \texttt{Proofs/ZdgMat4Gamma.lean} and \texttt{ZdgMat3.lean}, \texttt{ZdgMat4.lean}, \texttt{ZdgMat4Gamma.lean} under \texttt{Proofs/Check/}, in the repository below, at the commit shown.
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
\texttt{1f51aebb1468d01b8db5174cfe7a5ed2b6aa3a6e}
\end{center}
The exported theorems are:
\begin{itemize}
\item \texttt{ZdgMat3.cliqueNum\_mzdg} (Theorem~\ref{A});
\item \texttt{ZdgMat3.cliqueNum\_czdg} (Theorem~\ref{B});
\item \texttt{ZdgMat3.loopClique\_czdg} (Theorem~\ref{C});
\item \texttt{ZdgMat4.cliqueNum\_czdg} (Theorem~\ref{D}) and \texttt{ZdgMat4.model} (Theorem~\ref{M});
\item \texttt{ZdgMat4.cliqueNum\_mzdg} (Theorem~\ref{E});
\item \texttt{ZdgInc.bound} (Lemma~\ref{key}, stated for abstract incidence structures).
\end{itemize}

\end{document}